\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Polygonal helices on arbitrary meshes]{Removing the length ratio restriction in local rigidity of polygonal helices}
\begin{abstract}
For fine prescribed spatial steps we extend the local
hull volume bound at the optimal convex arc to arbitrary
positive length ratios. A projected angle change can be
exceptionally small immediately after a long interval.
We retain its exact dependence on the three neighboring
knot positions and sum the errors of supporting planes
over disjoint intervals. As a consequence, uniqueness of
the continuum helix among connected maximizers would imply
Gori's spatial assertion for all sufficiently fine lists,
including the classification of all maximizing systems.
\end{abstract}
\maketitle

\section{Result}
Let $l$ be an ordered list of positive lengths of sum one
and $H_l$ the optimal signed polygonal arc of \cite{Arc}.
Write $W$ for sixfold spatial hull volume.
\begin{theorem}\label{main}
There exist $h_0,\epsilon>0$ such that whenever
$\max_i l_i<h_0$, a path of these ordered lengths with
all forward unit directions within $\epsilon$ of those
of $H_l$ after a common orthogonal map satisfies
$W\le W(H_l)$. Equality requires a congruent labelled
path.
\end{theorem}
We give the changes to the proof in \cite{Mesh}, on
which the theorem depends. The only restriction on
lengths now is small maximum. In particular an arbitrarily
large number of tiny steps may precede one large step.

\begin{corollary}\label{all}
Suppose every compact connected set of Hausdorff length
at most one maximizing $W$ in space is a unit-length
one-turn helix of pitch angle $\arcsin(1/\sqrt3)$ up to
isometry. Then for all sufficiently small $\max l_i$
every maximizing connected system with the prescribed
lengths is an optimal signed polygonal arc, for some
order and up to isometry. All orders work.
\end{corollary}
This is a conditional result on the spatial problem of
\cite{K}.

\begin{proof}[Proof of Corollary~\ref{all}]
Otherwise first consider optimizing endpoint trees of
mesh tending to zero. After translation, any sequence
has a subsequence converging in Hausdorff distance to a
maximizing continuum. Indeed by \cite{Fine} their values
converge to the continuum value and their leaf counts
are bounded. Suppress degree two vertices and take
a fixed remaining tree along a subsequence. The
constant-speed parametrizations of its arcs have
uniformly convergent subsequences with sum of limiting
lengths at most one. Their union is the required limit.
By hypothesis it is a helix. Theorem on limiting directions
in \cite{Fine} now gives paths with uniform direction
convergence in arclength. The same convergence holds
for $H_l$ without a ratio bound by the clock calculation
of \cite[Section 2]{Mesh}. Thus Theorem~\ref{main}
forces eventual equality with $H_l$, since that arc
is itself a competitor. The argument by subsequences
gives a uniform threshold. The sliding argument of
\cite[Corollary 3]{Short} now applies: if an interior
contact mark is left to last both endpoint choices must
give strict paths, whereas they either allow branching
or reverse just one terminal step, impossible for the
common strict determinant sign when there are at least
four steps. The signed value is independent of order
by \cite{Arc}.
\end{proof}

\section{Which estimates need replacing}
We use the notation of \cite{Mesh}. In height coordinates
the reference polygon has knots
$(P(\theta_i),t_i)$, $P(t)=(\cos t-1,\sin t)$ on
$[0,T]$, $T=2\pi$, with
\[
 d_i=t_{i+1}-t_i,\quad
 \theta_{i+1}-\theta_i=2\arctan(d_i/\lambda),\quad
 \theta_0=0,\quad\theta_n=T.
\]
Here $h=\max d_i\to0$ and $\lambda=2+O(h^2)$.
Add $\eta I_h G$ to obtain $R$, with $G$ fixed smooth
and compactly supported in the open interval and $I_h$
linear interpolation. The actual curve is $R+g$ with
$g$ polygonal, zero at both ends, $\|g'\|_2\le3\eta$,
$\eta\to0$ and $\|g'\|_\infty=o(1)$. We retain the
order of limits in \cite{Mesh}.

The energy expansion and compactness use only $h\to0$.
In the middle projected charts and the two end profiles
of \cite{Mesh}, at each knot $t_i$ replace the angular
argument locally on the two incident steps by
\[
                  \theta_i+(2/\lambda)(t-t_i).
\]
This changes the two neighboring angular values by
$O(d_{i-1}^3)$ and $O(d_i^3)$ respectively. The error
in each secant slope is $O_\sigma(d_j^2)$ on its own
interval, which is $o(d_{i-1}+d_i)$ on the pair.
The smooth local comparison has derivatives through
order two converging uniformly to those for the limiting
circle. This proves the same lower bounds on slope
jumps relative to the two adjacent abscissa steps,
including ratios tending to zero. Nothing in the
trapezoid, midpoint or mixed area arguments uses
comparability once these bounds hold.

For the radial change of variables the reference
velocities still have bounded total variation: before
the smooth field their horizontal parts are rotated
circle side midpoints times $2/\lambda$, and changes
of successive averages of $G'$ sum to a bounded amount.
We justify the reference fans directly by their projected
edge supports below, without requiring convex position
of all perturbed velocity points. The only remaining
estimate to replace is that for rays on a fan close
to its own apex.

\section{Projected angles at the lower apex}
Write $Q(s)=R_{\rm hor}(s)/R_3(s)$ for $s>0$.
On a fixed small initial interval use the negative
first coordinate as abscissa. In the following comparisons
constants are absolute for sufficiently large indices
depending on $G$. For an edge with times $0<a<b$ on
this interval the projected abscissa increment is
comparable to $b-a$. The unnormalized fan normal
$R(a)\times R'$ has norm comparable to $ab$.
At three consecutive positive knots $a,b,c$, write
$d=b-a$, $e=c-b$. The absolute jump $J_b$ of projected
slope satisfies
\begin{equation}\label{jump}
              J_b\asymp (d+e)\frac{a+e}{c}.
\end{equation}
The jumps are all in the direction of convexity.

Here is a proof. First omit the field. Horizontal velocities
are rotated side midpoints as above, and $Q(a)$ is their
time-weighted prefix average. For two adjacent velocities
the increase of abscissa is comparable to the sum of
their time steps by the midpoint formula. More generally
the abscissa difference is comparable to the difference
of time midpoints by summation. Thus for the velocity
$v$ on $[a,b]$, the abscissa difference from $Q(a)$
is comparable to $b$, by averaging. Since
$Q(b)-Q(a)=(d/b)(v-Q(a))$, this proves both size
assertions, using bounded graph slopes.

For the following velocity $w$, the doubled area of the projected triangle with vertices $Q(a),Q(b),Q(c)$ equals
\[
                  \frac{de}{bc}|\det(v-Q(a),w-Q(a))|.
\]
The line through the two side midpoints before rotation
is parallel to the circle chord from angular knot $a$
to angular knot $c$, halfway between that chord and
the intervening vertex at $b$. The vertex distance
from the chord is comparable to $de$. The preceding
vertices at times $x\le a$ are on the opposite side
with distances comparable to $(a-x)(c-x)$, by the
product of the two half-angle sines. Averaged at both
ends of the preceding intervals with time weights
these latter quantities are comparable to $ac$.
Indeed the trapezoid sum dominates the integral by
convexity, whose average is at least $ac/3$, and
$ac$ bounds every term. Therefore the determinant is
comparable to
\[
              (d+e)(de+ac)=(d+e)b(a+e).
\]
Dividing the doubled area by the two abscissa increments
proves \eqref{jump} with consistent orientation.
For the field, on a sufficiently short initial interval
it vanishes identically. On the rest use the local
two-step comparison of the preceding section away from
zero, including knots at the transition. The limiting
projected curve has nonzero abscissa derivative and
curvature bounded above and below right up to zero
by Taylor expansion of $P(t)/t$. On any fixed compact
subinterval away from zero the factor $(a+e)/c$
tends uniformly to one, proving the claim with the
same type of absolute constants.

The two projected fans indeed support $R$. Near the
apex use the convex graph just proved, with the distant
parameters strictly separated by the limiting tangent
at zero ($\sin t<t$). In compact interior charts use
the strict limiting supports and the secant argument
above. For edges tending to the opposite endpoint,
the limiting support can meet the trace at the apex
as well. But both end neighborhoods are unchanged by
the field, and the unperturbed fans are supporting
by \cite{Arc} or direct positivity of midpoint triples.
The remaining compact middle has strict separation
from the limiting line $x=0$. This subsequence argument
covers every edge. The first interval at the apex
has zero fan area, and its projected point is the
first positive knot. Reversal and reflection give the
second fan. Thus the signed reference volume and radial
identity of \cite[Section 4]{Mesh} hold.

\section{Support losses}
Take each complete mesh edge $[a,b]$ with $0<a<\sigma$,
$b\le2\sigma$, and put $d=b-a$. Let $N$ be the outward
unit normal of its lower fan triangle. We only have to
test supporting inequalities at knots $s\le4\sigma$.
For $s\ge4\sigma$ there is uniform strict separation
for fixed sufficiently small $\sigma$ and large indices,
by convergence to the limiting supports for
$0\le t\le2\sigma$ including the limiting tangent at
zero. The tilts below are uniformly $o(1)$.

The loss $-N\cdot R(s)$ is bounded below by a fixed
positive constant times the following quantities:
\begin{align}
 s(s-b)(s-b+ad/b)&\qquad (s>b),\label{right}\\
 s(a-s)(a-s+d)&\qquad (a/2\le s<a),\label{left}\\
 s a(d+L_a)&\qquad (0<s<a/2).\label{far}
\end{align}
Here $L_a$ is the smaller of $a/4$ and $a-y$, where
$y$ is the last right endpoint of an interval of length
at least $a/4$ ending by $a$. Use $L_a=a/4$ if none
exists.

Indeed the horizontal part of $N$ has norm bounded
below and the projected abscissa increments are comparable
to the time increments. For the right side \eqref{jump}
at $b$ dominates both the next length and $ad/b$.
Every subsequent jump dominates the following length.
Weighting by the distance to $s$ and summing gives
at least a constant times $(s-b)^2$ from the left
rectangle sum of the decreasing distance. On the left
the jump at $a$ dominates $d$ whenever a positive knot
precedes it. For $s\ge a/2$ the jumps after $s$ up
to $a$ also dominate their preceding lengths, since
the first of the three times is then at least half
the central one. This gives the second bound. For
$s<a/2$ sum instead the following lengths times the
distances of their left ends from $s$. On $[s,a]$
this sum equals
\[
             \tfrac12\big((a-s)^2-\sum d_j^2\big)
       \ge \tfrac12(a-s)(a-s-\max d_j).
\]
The last factor is at least $L_a$: either the largest
length is below $a/4$ or the distance after that
interval alone suffices. Multiplication by the height
comparable to $s$ proves the three estimates.

\section{Tilting one plane}
Write $f=|g'|$, $H(x)=\int_0^x f$, and
\[
         E=E_{ab}=H(a)/a+f|_{(a,b)} .
\]
We have $\sup E=o(1)$ and
\begin{equation}\label{hardy}
       \sum_{[a,b]}\frac{ad}{b} E^2\le C\eta^2 .
\end{equation}
Indeed $(ad/b)(H(a)/a)^2=H(a)^2(1/a-1/b)$ is
bounded by $\int_a^b(H(x)/x)^2dx$. The Hardy inequality
bounds the total by $4\int f^2$, also obtained by
integration by parts and Cauchy--Schwarz. The other
term is immediate.

Use a functional $N_*=N+D$ vanishing at $(R+g)(b)$.
When $E\le c_0 ad$ for a sufficiently small fixed
$c_0$, take the plane through the actual edge and
the apex, with unchanged horizontal normal length.
Then $|D|\le C E/b$. Indeed at the two knots the
projected changes are $O(E)$ and their difference is
$O(d E/b)$. For the latter assertion divide the two
position vectors by their own times before taking
horizontal to vertical ratios. The difference of
$g(a)/a,g(b)/b$ is at most $dE/b$ by linearity.
The reference divided positions have bounded Lipschitz
constant since the prefix velocities vary by $O(t)$
up to time $t$ and the field is smooth. Thus the
projected edge direction changes by $O(E/b)$ and
the intercept satisfies the same bound. This tilt is
uniformly small, since $E/b\le\min(\sup E/b,c_0 b)$.

When $E>c_0 ad$, change just the vertical component
to obtain vanishing at $b$. Then $|D|\le C H(b)/b$
and the absolute residual at $a$ is at most
\[
                 C ad E/b\le C E^2/b
\]
by the same divided-position estimate, now subtracting
the vertical corrections needed at the two ends.
In both cases the residual on the whole actual edge
is therefore at most $C E^2/b$. This suffices for
the linear term in the radial identity of \cite{Mesh}:
on a reference ruling point $Y=\alpha R(t)$,
$a\le t\le b$, the value of $N_*$ is
$-\alpha N_*\cdot g(t)+O(E^2/b)$. Dividing by the
tilted support distance from the fixed interior point
costs at most $C|D||g(t)|\le C E^2$ in this linear
term. Thus it suffices to bound the positive maximum
of $N_*\cdot(R+g)$, together with $C E^2/b$, summed
with weights $abd$ by the fan area estimate.

For $s>b$ subtract the residual at $b$. In addition
to $-N\cdot R(s)$ the errors to cover are at most
\[
               C\int_b^s f + C E(s-b)(1+s/b).
\]
Indeed $|D\cdot R(b)|\le CbE$ and the divided positions
are Lipschitz. For $a/2\le s<a$ use $a$ instead, at
cost $C E^2/b$ plus
\[
                         C\int_s^a f + C E(a-s).
\]
Here $|D\cdot R(a)|\le Ca E$ by the projected tilt
or the purely vertical choice. For $s>b$ the term
in $E$ is absorbed by half of \eqref{right} with
remainder at most $C E^2 s/b^2$ by completing the square.
For $a/2\le s<a$ the analogous remainder is at most
$C E^2/b$. In fact when $d\le a$ use the square
in \eqref{left}, and when $d>a$ use
$a-s\le a$ and the term $a d(a-s)$ in that bound.
All these remainders after summation cost at most
$C\sigma\eta^2$ by \eqref{hardy}, since $s,b\le4\sigma$.

For $0<s<a/2$ direct evaluation gives errors at most
\[
                    C H(s)+C s H(b)/b
\]
after using half of \eqref{far}. Indeed in the
small-$E$ case $|D\cdot R(s)|\le Cs E$ by the
divided-position bound from $b$, absorbed by choosing
$c_0$ small. In the other case the tilt is vertical
and gives precisely the second allowance.

\section{Summing the nearby errors}
For the integrals of $f$ to the right, the supremum of
the residual after the remaining loss in \eqref{right}
is bounded by
\[
 C\int_b^{4\sigma}
        (f(x)-c[b(x-b)+ad])_+\,dx
\]
for an absolute $c>0$, by integrating the subtracted
linear function only up to $s$ first. For the left
range \eqref{left} the analogous bound is
\[
 C\int_{a/2}^a (f(x)-c a(b-x))_+\,dx .
\]
At fixed $x$ put $F=f(x)/c$. For the right integral,
eligible intervals have $b\le x$ and
\[
                  a(x-a)\le b(x-b)+ad\le F.
\]
Those with $a\le x/2$ have $ab\le2F$, so their weights
$abd$ sum to at most $2xF$. The others have starts
within $2F/x$ of $x$, so disjointness gives the same
bound. For the left integral $x\le a\le2x$ and
$a(b-x)\le F$. If $b\ge2a$ then $ab\le2F$, and
the weights sum to at most $4\sigma F$. Otherwise
$ab\le8x^2$ and the intervals lie in $[x,x+F/x]$.
This bounds the sum by $8xF$. The point $x=0$ does
not affect the integrals. Fubini now gives total cost
$C\sigma\int f^2=O(\sigma\eta^2)$.

\section{Earlier knots and large preceding steps}
The remaining quantity to sum with weights $abd$ is
\[
 \sup_{0<s<a/2}
       \big(C H(s)+C s H(b)/b-c s a(d+L_a)\big)_+ .
\]
Since $H(s)+sH(b)/b\le6\eta\sqrt s$, this is at most
$C'\eta^2/(a(d+L_a))$. When $b>2a$ the weighted cost
is at most $C b\eta^2$, summable to $C\sigma\eta^2$
by $b\le2d$. When $b\le2a$ and $L_a=a/4$ the weighted
cost is at most $C d\eta^2$.

In the remaining case group $a$ by dyadic ranges
$r\le a<2r$ and by the preceding endpoint $y$ from
\eqref{far}. There are at most eight possibilities for
$y$ per range by disjointness and preceding lengths
at least $r/4$. Now $d+L_a=b-y$ and the supremum
is at most
\[
 \Phi(b-y),\qquad
 \Phi(v)=\sup_{0<s\le r}
       s\left(C H(s)/s+C'\eta/\sqrt r-c r v\right)_+ .
\]
The function is decreasing, so the weighted cost for
this group is at most $C r^2\int_0^\infty\Phi(v)\,dv$
by integrating over disjoint translated intervals
$[a-y,b-y]$.

Set $B(x)=\sup_{x\le s\le r}H(s)/s$ for $0<x\le r$.
The uncentered maximal inequality gives
$\int_0^r B^2\le C\eta^2$ since every interval $[0,s]$
in this supremum contains $x$. For any fixed $s$ in
the definition of $\Phi$, integrate its positive part
over $0<x\le s$ and then enlarge the domain to obtain
\[
 \Phi(v)\le\int_0^r
       \left(C B(x)+C'\eta/\sqrt r-c r v\right)_+dx .
\]
Integration in $v$ gives at most $C\eta^2/r$. The
group cost is therefore $C r\eta^2$ and summing the
dyadic ranges costs $O(\sigma\eta^2)$, with no factor
depending on the number of scales.

This proves the integrated apex estimate of \cite{Mesh}
on arbitrary meshes. Complete intervals were used
only to bound nonnegative allowances. The first edge
has zero area on this fan. The opposite apex follows
by reversal and reflection. The middle and chord
bounds apply by Section 2, so the same weak-limit
deficit argument of \cite[Sections 3 and 9]{Mesh}
proves Theorem~\ref{main}.

The module \texttt{Item20Graded.lean} verifies scalar
identities and inequalities for the projected angles,
the discrete Hardy weight, large tilt and interval
estimates. The geometry and integral estimates are
written arguments.

\end{document}